\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[left=21.5mm,right=21.5mm,top=21mm,bottom=21mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,booktabs}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage{graphicx,enumitem,xurl,needspace,fancyhdr,titlesec,xcolor}
\definecolor{link}{HTML}{15536A}
\definecolor{ink}{HTML}{152938}
\definecolor{muted}{HTML}{4B5A65}
\usepackage[colorlinks,linkcolor=link,urlcolor=link,citecolor=link,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Induced paths and stable substitutions in independence polynomials},
 pdfauthor={Chengyi Fang (MathLab, project lead)},pdfsubject={Real stability and signed vertex weights},
 pdfkeywords={independence polynomial, induced paths, claw-free graph, proper interval graph, real stability}}
\setlist{itemsep=.25em,topsep=.30em,leftmargin=1.6em}
\titleformat{\section}{\color{ink}\bfseries\large}{\thesection}{.65em}{}
\titleformat{\subsection}{\color{ink}\bfseries}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{1.25em plus .18em minus .1em}{.40em}
\titlespacing*{\subsection}{0pt}{1.25em plus .18em minus .1em}{.40em}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}
\newcommand{\ipR}{\mathbb R}
\newcommand{\ipC}{\mathbb C}
\newcommand{\ipHH}{\mathbb H}
\newcommand{\ipind}{\mathbf 1}
\newcommand{\ipbx}{\mathbf x}
\newcommand{\ipby}{\mathbf y}
\newcommand{\ipbX}{\mathbf X}
\newcommand{\ipbb}{\mathbf b}
\newcommand{\ipbu}{\mathbf u}
\DeclareMathOperator{\ipImag}{Im}

\begin{document}
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\thispagestyle{plain}
\begin{center}
{\fontsize{20}{23}\selectfont\color{ink}\bfseries Induced paths and stable substitutions\\in independence polynomials\par}
\vspace{.85em}
{\large Chengyi Fang\par}
\vspace{.28em}
{\small\color{muted} MathLab, project lead \enspace$\cdot$\enspace 27 December 2026\par}
\end{center}

\begin{abstract}
We characterize the nonnegative linear substitutions that make a graph's
independence polynomial real stable under every positive rescaling of the
vertex weights. The graph must be claw-free. On each induced path, two
edges whose starting indices have opposite parity must pass a geometric
test. Unless one edge collapses, the two segments of normalized coefficient
vectors must be collinear with disjoint relative interiors. We also classify
the signs giving only real roots under every choice of positive magnitudes
on a claw-free graph. Pairwise nonproportional forms are possible exactly
for graphs admitting a proper interval ordering. A phase-weighted expansion over pairs of independent
sets proves sufficiency. For necessity, a local perturbation on a forbidden
path violates the Laguerre inequality.
\end{abstract}

\section{The two classifications}

For a finite simple graph $G=(V,E)$ write
\[
 I_G(\ipbu)=\sum_{S\text{ independent}}\prod_{v\in S}u_v,
 \qquad \alpha=\max_{S\text{ independent}} |S|.
\]
A real polynomial is \emph{stable} if it is nonzero when all its arguments lie
in $\ipHH=\{z\in\ipC:\ipImag z>0\}$. At each vertex fix a nonzero linear form
$L_v(\ipbX)=\sum_{i=1}^q a_{vi}X_i$ with $a_{vi}\ge0$. For
$\ipbb\in\ipR_{>0}^{V}$ set
\begin{equation}\label{eq:hom}
 F_{\ipbb}(z,\ipbX)=\sum_{S\text{ independent}}
       z^{\alpha-|S|}\prod_{v\in S} b_v L_v(\ipbX),
 \qquad p_v=\frac{(a_{vi})_{i=1}^q}{\sum_{i=1}^q a_{vi}} .
\end{equation}
An induced path $v_0,\dots,v_n$ consists of distinct vertices whose only
edges are the consecutive pairs. Edge $i$ joins $v_i$ to $v_{i+1}$.
A sign assignment has the \emph{path property} if on each induced path
all sign changes occur on edges of one parity. Zero or one change is
allowed. A graph is claw-free if no vertex has three mutually
nonadjacent neighbours.

\begin{theorem}\label{thm:main}
The following conditions are equivalent.
\begin{enumerate}[label={\normalfont(\arabic*)}]
\item $F_{\ipbb}$ is stable for every $\ipbb>0$.
\item $I_G((b_v L_v(\ipbX))_{v\in V})$ is stable for every $\ipbb>0$.
\item $G$ is claw-free, and the signs of $L_v(\ipbx)$ have the path property
for every real $\ipbx$ with $L_v(\ipbx)\ne0$ for all $v$.
\item $G$ is claw-free, and the following finite test holds on every induced
path. For edges $i,j$ of opposite parity consider the segments
$[p_{v_i},p_{v_{i+1}}]$ and $[p_{v_j},p_{v_{j+1}}]$.
Either at least one segment is a point, or the two segments lie on one
line and have disjoint relative interiors.
\end{enumerate}
\end{theorem}

For $L_v=X+t_vY$ with $t_v\ge0$, condition (4) simply tests whether the
open intervals between the corresponding labels are disjoint. Indeed
$t\mapsto t/(1+t)$ is increasing. If all labels are distinct, the middle
label on every induced three-vertex path must lie strictly between its
neighbours. This forces strict monotonicity along every induced path,
which in turn suffices for the interval test.

\begin{theorem}\label{thm:sign}
Let $G$ be claw-free and fix $s_v\in\{-1,1\}$. Then
\[
 \bigl[\text{for every }\ipbb>0,\quad
    I_G((b_vs_vt)_{v\in V})\text{ has only real zeros}\bigr]
 \quad\Longleftrightarrow\quad
 \bigl[s\text{ has the path property}\bigr].
\]
Failure is witnessed on an induced path of order $2m+3$, $m\ge0$, with
equal signs at the endpoints and the opposite sign everywhere inside.
\end{theorem}

The universal quantifier matters. On the path of order three the weights
$(1,-1,1)$ give $1+t+t^2$, while $(1,-5,1)$ give $1-3t+t^2$.

\paragraph{Relation to previous results.}
Chudnovsky and Seymour proved real-rootedness for unweighted claw-free
graphs \cite[Theorem 1.1]{CS}. Engstr\"om extended this to nonnegative
vertex weights \cite[Theorem 2.5]{E}. Lass gave a proof by Mehler
formulae \cite{L}. Leake and Ryder \cite[Theorem 3.5 and Corollary 3.6]{LR}
characterized same-phase stability by claw-freeness. This is the case of
proportional forms in Theorem~\ref{thm:main}. At the other extreme, with
one independent coordinate per vertex, their Proposition 3.7 gives
completeness on each connected component. Our test treats arbitrary
families of forms between these extremes, including repeated rows and
dependencies among different rows. Theorem~\ref{thm:sign} allows a
prescribed mixture of positive and negative weights.

For each fixed $\ipbb>0$, conditions (1) and (2) of
Theorem~\ref{thm:main} are equivalent by the general homogenization
theorem of Borcea, Br\"and\'en and Liggett \cite[Theorem 4.5]{BBL}.
The coefficients are nonnegative and the degree is $\alpha$ since
every maximum independent set gives a nonzero top-degree term.
In the coordinate order $(z,\ipbX)$ put $e=(1,0,\ldots,0)$.
For a stable polynomial, hyperbolicity in direction $e$ follows
from their condition (4) by taking a limit of strictly positive
directions, since $F_{\ipbb}(e)=1$. Conversely, their condition (3)
shows that hyperbolicity in this direction suffices. Thus stability
can also be tested by real-rootedness in $z$ for all fixed real
$\ipbx$. The additional question here is which graphs and rows pass
the test simultaneously for all $\ipbb>0$. We give a direct proof
of the full equivalence without invoking the homogenization theorem.

The independent-set pairing used below comes from the
Christoffel--Darboux identities of Bencs \cite{B}. Leake and Ryder
\cite[Section 6]{LR} also discuss multivariate extensions of those
identities. Here we mark a selected vertex by its own argument and
control the signed sum of arguments by cutting them at real levels.
This gives both polynomials in Theorem~\ref{thm:main} directly.

\section{A phase bound from threshold words}

Write $N[P]$ for $P$ together with all its neighbours. Given complex
activities $u_v$ and real marks $f_v$, put
\[
 w(A)=\prod_{v\in A}u_v,\qquad f(A)=\sum_{v\in A}f_v,\qquad
 Z=I_G(\ipbu),\qquad D=\sum_{A\text{ independent}} f(A)w(A).
\]
For a vertex set $P$, let $\mathcal B(P)$ be the ordered pairs of
independent sets $(A,B)$ with $A\cup B=P$. We allow a common vertex.
Write $\Delta_f(A,B)=f(A)-f(B)$.

\begin{lemma}\label{lem:identity}
For every finite simple graph,
\begin{equation}\label{eq:identity}
 2\ipImag(D\overline Z)=
 \sum_{\substack{\varnothing\ne P\subseteq V\\G[P]\text{ connected}}}
 \bigl|I_{G-N[P]}(\ipbu)\bigr|^2
 \sum_{(A,B)\in\mathcal B(P)}
 \Delta_f(A,B)\,\ipImag\bigl(w(A)\overline{w(B)}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Expand $D\overline Z-Z\overline D$ over ordered pairs $(S,T)$ of
independent sets and take imaginary parts. Split
$f(S)-f(T)$ over the connected components of $G[S\cup T]$. For a
distinguished component $P$, restriction gives a pair in $\mathcal B(P)$.
The remaining sets $S\setminus P,T\setminus P$ avoid $N[P]$.
Conversely any two independent sets of $G-N[P]$ can be joined to the
chosen pair on $P$, and restriction recovers the choices uniquely.
The sum of the outside products, with conjugation on the second set,
is the real factor $|I_{G-N[P]}|^2$. A shared vertex is isolated in
$G[S\cup T]$ and its component has zero mark difference.
\end{proof}

\begin{lemma}\label{lem:phase}
Suppose $u_v=r_v e^{i\theta_v}$, $r_v>0$, $-\pi<\theta_v<\pi$.
If
\begin{equation}\label{eq:gap}
  |\Delta_\theta(A,B)|\le\pi
  \quad\text{whenever }G[P]\text{ is nonempty and connected and }
        (A,B)\in\mathcal B(P),
\end{equation}
then $I_G(\ipbu)\ne0$.

For a claw-free graph, \eqref{eq:gap} holds if
$-a\le\theta_v\le b$ for some $a,b\ge0$ with $a+b\le\pi$, and on
every induced path all strict crossings of each real level occur at
edges of one parity. A strict crossing of $c$ means that the two endpoint
values lie strictly on opposite sides of $c$.
\end{lemma}

\begin{proof}
Take $f_v=\theta_v$ in \eqref{eq:identity}. Each inner summand is
\[
 \Delta_\theta(A,B)\sin\bigl(\Delta_\theta(A,B)\bigr)
               \prod_{v\in A}r_v\prod_{v\in B}r_v\ge0.
\]
Induct on the number of vertices, using that \eqref{eq:gap} passes to
induced subgraphs. If every phase is zero, $Z$ is positive, including on
the empty graph. Otherwise choose $v$ with $\theta_v\ne0$.
The summand for $P=A=\{v\}$ and $B=\varnothing$ is positive, and its
outside factor is positive by induction. Hence $2\ipImag(D\overline Z)>0$.

For the second assertion, a common vertex of a pair in $\mathcal B(P)$
forces $P$ to be a singleton and the difference to vanish. Otherwise
$A,B$ are disjoint colour classes of $G[P]$. Every vertex has at most two
neighbours in $P$, since its neighbours belong to the opposite colour
class. A longest simple path therefore covers $P$. An internal vertex
already has two neighbours on the path and an outside neighbour at either
end would extend the path. The only possible extra edge joins its
endpoints, in which case $G[P]$ is an even cycle.

List these vertices in path order. In the cycle case both the list
without the first vertex and the list without the last vertex are induced
paths. The only two path edges that need not occur together in one of
these lists are the first and last, and their indices have equal parity.
Thus all switches of the word $\ipind_{\theta_v>c}$ occur on one parity
when $c$ differs from every $\theta_v$. The conclusion extends to every
$c$ by moving it slightly upward. The word $\ipind_{\theta_v<c}$ is
handled by moving downward.

In the alternating sum of either binary word, pair consecutive entries
starting at the non-switch parity. Each pair cancels, and at most two
endpoints remain. If both remain they have opposite coefficients.
The absolute value of the alternating sum is therefore at most one.
Apply this to
\[
 \theta_v=\int_0^b\ipind_{\theta_v>c}\,dc
              -\int_{-a}^0\ipind_{\theta_v<c}\,dc .
\]
These are finite sums of interval lengths. The resulting bound on
$|\Delta_\theta(A,B)|$ is $a+b$.
\end{proof}

\subsection{Sufficiency in the two theorems}

For Theorem~\ref{thm:sign}, let $t\in\ipHH$ with argument $\gamma$.
The phases of $b_vs_vt$ lie in $\{\gamma-\pi,\gamma\}$, with all
nontrivial level crossings given by the prescribed sign changes.
Use Lemma~\ref{lem:phase} with $a=\pi-\gamma$, $b=\gamma$. Conjugation
excludes zeros in the lower half-plane.

Suppose now that condition~(3) of Theorem~\ref{thm:main} holds. The assertion about
strict sign changes remains true at a real vector where some forms
vanish. Indeed, adding a sufficiently small positive multiple of $\ipind$
preserves any two specified strict changes and makes all evaluations
nonzero, because every row sum is positive.

Let $\ipbX=\ipbx+i\ipby$ with $\ipby>0$, and put $\phi_v=\arg L_v(\ipbX)$.
Every $\phi_v$ is in $(0,\pi)$. Take $z\in\ipHH$ or $z=1$, and write
$\gamma=\arg z$. The activities $u_v=b_v L_v(\ipbX)/z$ have arguments
$\theta_v=\phi_v-\gamma$. For any level $c$ strictly crossed by some
edge, $h=c+\gamma$ lies in $(0,\pi)$. The real test
\[
 L_v(\ipby\cos h-\ipbx\sin h)=|L_v(\ipbX)|\sin(\phi_v-h)
\]
has the same sign as $\theta_v-c$, including equality. By (3) the
crossings on each induced path have one parity. Lemma~\ref{lem:phase}
applies with $a=\gamma$ and $b=\pi-\gamma$. Since
$F_{\ipbb}(z,\ipbX)=z^\alpha I_G(\ipbu)$, this proves both (1) and (2).

\section{A local obstruction on an odd path}

For a real polynomial $Q$ put
\[
 \mathcal L(Q)=Q'(0)^2-Q(0)Q''(0)
              =\bigl([t]Q(t)\bigr)^2
                    -2Q(0)[t^2]Q(t).
\]
The product rule gives
$\mathcal L(PQ)=Q(0)^2\mathcal L(P)+P(0)^2\mathcal L(Q)$.
Consequently $\mathcal L(Q)\ge0$ if $Q$ has only real roots, since this
holds for every real linear factor and constant. This is the Laguerre
inequality at zero. It passes to coefficientwise limits.

For vertex activities $b_v(A_v+tB_v)$, suppose this inequality holds for
every positive $\ipbb$. Then it holds on every induced subgraph with the
same $A_v,B_v$. Fix the magnitudes on that subgraph and let all other
magnitudes tend to zero. This observation applies to real-rootedness in
Theorem~\ref{thm:sign} after any invertible real affine change of the
variable. Under condition~(2) of Theorem~\ref{thm:main} take $\ipbX=\ipbx+t\ipind$ with $\ipbx$
real. The resulting polynomial has no zero in $\ipHH$ and has real
coefficients. Under (1) take in addition $z=1+\epsilon t$, with
$\epsilon>0$, and let $\epsilon$ decrease to zero in the inequality.
Thus either (1) or (2) gives the inequality on all induced subgraphs for
\begin{equation}\label{eq:line}
 A_v=L_v(\ipbx),\qquad B_v=L_v(\ipind)>0 .
\end{equation}

An induced claw is impossible under either hypothesis. Put
$\ipbx=-2\ipind$ and $b_v=1/B_v$ on its vertices. Separating independent
sets according as the centre is absent or present gives
$Q(t)=(t-1)^3+t-2$ with $\mathcal L(Q)=4^2-(-3)(-6)=-2$.

\begin{lemma}\label{lem:obstruction}
Let an induced path have $2m+3$ vertices, $m\ge0$. Suppose that at each
endpoint $A_v<0$ and $B_v>0$, whereas $A_v>0$ at each internal vertex.
There are positive magnitudes $b_v$ for which the independence polynomial
on the path with activities $b_v(A_v+tB_v)$ has negative $\mathcal L$.
The internal slopes $B_v$ can be arbitrary real numbers.
\end{lemma}

\begin{proof}
Remove the centre $c$, leaving two paths of $m+1$ vertices each, listed
from the original endpoints. Give every remaining internal vertex
constant activity $\delta>0$ at $t=0$. To prescribe the two endpoint
activities put
\[
 U_0=U_1=1,\qquad U_{j+2}=U_{j+1}+\delta U_j,\qquad
 u=-U_{m+1}/U_m .
\]
The constant activity $u$ at each endpoint requires a positive
magnitude because all $U_j>0$. On either half the independent-set
sum at zero for the first $j$ vertices satisfies
\[
 H_0=1,\qquad H_1=1+u,\qquad H_{j+2}=H_{j+1}+\delta H_j.
\]
Indeed, including the last vertex excludes its predecessor.
The recurrence gives $H_{m+1}=U_{m+1}+uU_m=0$.
Consecutive $H_j$ cannot vanish together since $\delta>0$ and $H_0=1$.
In particular $H_m\ne0$.

Let $P,Q$ be the two half-path polynomials in $t$. We have
$P(0)=Q(0)=0$. As $\delta\downarrow0$, $u\to-1$ and each half
converges coefficientwise to
\[
       1-\frac{A_v+tB_v}{A_v}
\]
for its endpoint $v$. Each limiting derivative is positive. Fix a small
$\delta>0$ for which $P'(0),Q'(0)>0$. Removing one more vertex nearest
the centre from each half gives polynomials $P_-,Q_-$ with
$P_-(0)=Q_-(0)=H_m$, also valid for $m=0$ with empty paths.

Give the centre magnitude $\lambda>0$. Separating the terms using the
centre gives $PQ+\lambda R$, where $R=(A_c+tB_c)P_-Q_-$ and
$R(0)=A_c H_m^2>0$. Hence
\[
 \mathcal L(PQ+\lambda R)
 =\lambda^2\mathcal L(R)-2\lambda R(0)P'(0)Q'(0)<0
\]
for every sufficiently small positive $\lambda$.
\end{proof}

\begin{proof}[Necessity in Theorems~\ref{thm:main} and~\ref{thm:sign}]
If the path property fails, choose two switches of opposite index
parity at minimum distance on a violating path. Any intervening switch
would form a closer such pair with one of them. Thus the subpath from
the start of the first edge to the end of the second has odd order
$2m+3$, with equal signs at its endpoints and the opposite sign at
every internal vertex.

For Theorem~\ref{thm:main}, negate the test vector if necessary to make
the endpoint evaluations negative. Equation~\eqref{eq:line} then gives
the hypotheses of Lemma~\ref{lem:obstruction}. For
Theorem~\ref{thm:sign}, let $s_0$ denote the common endpoint sign and
substitute $s_0(t-1)$ for the variable. Now $A_v=-s_vs_0$ and
$B_v=s_vs_0$. The same lemma contradicts the inherited inequality on
the induced path. This proves Theorem~\ref{thm:sign} and the necessity
of (3) in Theorem~\ref{thm:main}.
\end{proof}

\section{The geometry of two edges}

A positive rescaling of a row leaves its signs unchanged. On rows $p$
of sum one, any threshold comparison $p\cdot t-r$ is the linear test
$p\cdot(t-r\ipind)$. Two strict crossings at the same threshold persist
when the threshold moves within a small open interval, so all finitely
many vertex values can be avoided.

\begin{lemma}\label{lem:segments}
Let $A,B,C,D$ be points whose coordinates sum to one, with $A\ne B$
and $C\ne D$. No linear projection admits a threshold strictly between
both pairs of projected endpoints if and only if $[A,B]$ and $[C,D]$
are collinear with disjoint relative interiors.
\end{lemma}

\begin{proof}
Suppose there is no such projection. For any linear functional $f$
with $f(A)<f(C)<f(B)$ we would have $f(D)=f(C)$, since otherwise
the two projected open intervals overlap. This equality would persist
after adding a sufficiently small multiple of each coordinate functional
to $f$, forcing $C=D$. Thus such an $f$ cannot exist.

Choose $g$ with $g(A)=0$ and $g(B)=1$ by scaling and translating a
coordinate on which $A,B$ differ. Translation on the unit-sum hyperplane
is represented by a linear functional as above. Every linear functional
$h$ vanishing on $A,B$ must vanish on $C$, since otherwise $g+\lambda h$
could send $C$ to $1/2$. Applying this to the coordinate deviations
\[
 h_i(p)=p_i-A_i\sum_j p_j-(B_i-A_i)g(p)
\]
gives $C=A+g(C)(B-A)$. Interchanging $C,D$ gives the same formula for
$D$. On this common line $g$ is injective, so overlap of the relative
interiors would give a common strict threshold for $g$.

Conversely any linear projection crossing both segments is nonconstant
on their common line and hence injective there. The two interior
points sent to the threshold would coincide, contrary to disjointness.
\end{proof}

A point segment admits no strict crossing. Applying
Lemma~\ref{lem:segments} to every opposite-parity pair proves the
equivalence of (3) and (4), completing Theorem~\ref{thm:main}.

\section{Distinct forms and proper interval orderings}

A \emph{proper interval ordering} of a graph is an ordering in which,
whenever $i<j<k$ and $ik$ is an edge, both $ij$ and $jk$ are edges.
For the classical relationship with proper and unit interval graphs,
see \cite{LO,BW}. We will use just the ordering property.

\begin{corollary}\label{cor:proper}
Suppose that the normalized rows $p_v$ are pairwise distinct.
Universal stability in Theorem~\ref{thm:main} holds precisely when, in
each connected component that is not complete, the rows lie on one
affine line and their order on it is a proper interval ordering.
Complete components impose no condition. Thus $G$ admits universally
stable substitutions with pairwise nonproportional forms if and only if
it has a proper interval ordering. Two variables suffice.
\end{corollary}

\begin{proof}
By condition (4) the middle row of every induced three-vertex path lies
strictly between the other two rows. In a connected noncomplete component,
take an induced three-vertex path by starting along a shortest path
between nonadjacent vertices. Let $\ell$ be the line of these three rows
and let $H$ be the connected component containing this path in the graph
induced by all vertices with rows on $\ell$.

A vertex outside $H$ adjacent to $v\in H$ must have its row off $\ell$.
It must be adjacent to every neighbour of $v$ in $H$, since an induced
three-vertex path through $v$ would force it onto $\ell$. Propagating
through $H$ makes it adjacent to all of $H$. Together with the original
nonadjacent endpoints this again forces its row onto $\ell$, a
contradiction. Thus $H$ is the whole component.

Order the rows along $\ell$. Earlier neighbours of a vertex form a
clique, and so do later neighbours, by strict betweenness. Every shortest
path is induced, hence monotone by applying betweenness to consecutive
triples. Consecutive vertices in the ordering must therefore be adjacent.
If $i<j<k$ and $ik$ is an edge, the later-neighbour clique at $i$
first gives $(i+1)k$. Repetition gives $jk$, and the earlier-neighbour
clique at $k$ gives $ij$.

Conversely the ordering implies both neighbour-clique conditions. They
exclude claws and force monotonicity along induced paths, giving (4).
A complete component contains neither a claw nor a three-vertex induced
path. Concatenating the component orders gives a proper interval ordering
of $G$. Conversely, for any such ordering take distinct labels
$0<t_v<1$ increasing in that order. The forms
$L_v=(1-t_v)X+t_vY$ have distinct normalized rows in their prescribed
order on a single line. This gives the two-variable realization.
\end{proof}

\clearpage
\small\smallskip\noindent\textit{Formal proof.}
The \href{https://github.com/F1Justin/MathLab/tree/induced-paths-v1.0.0/papers/editions/induced-paths/lean}{Lean 4 supplement}
proves Theorems~\ref{thm:main} and~\ref{thm:sign} and
Corollary~\ref{cor:proper}, including the two-variable construction.
It uses finite level sums in Lemma~\ref{lem:phase} and a squared
parameter for $\delta$ in Lemma~\ref{lem:obstruction}.

\smallskip\noindent\textit{Authorship.}
Chengyi Fang initiated MathLab, set its research and verification goals and authorized publication.
OpenAI Codex agents developed the mathematics, wrote the manuscript and Lean proofs and ran the checks. There was no independent human verification.
The text is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} and the original code under the MIT license.


\begin{thebibliography}{BBL}

\bibitem[B]{B}
F. Bencs, \emph{Christoffel--Darboux type identities for the independence
polynomial}, \href{https://doi.org/10.1017/S0963548318000135}{Combin.
Probab. Comput. \textbf{27} (2018), 716--724}.
See also \href{https://arxiv.org/pdf/1409.2527v1\#page=2}{arXiv:1409.2527v1,
Theorems 1.4 and 1.7}.

\bibitem[BBL]{BBL}
J. Borcea, P. Br\"and\'en and T. M. Liggett, \emph{Negative dependence and
the geometry of polynomials}, \href{https://doi.org/10.1090/S0894-0347-08-00618-8}{J.
Amer. Math. Soc. \textbf{22} (2009), 521--567}.
See \href{https://arxiv.org/pdf/0707.2340\#page=23}{Theorem 4.5}.

\bibitem[BW]{BW}
K. P. Bogart and D. B. West, \emph{A short proof that \textquotedblleft proper = unit\textquotedblright},
\href{https://doi.org/10.1016/S0012-365X(98)00310-0}{Discrete Math.
\textbf{201} (1999), 21--23}.

\bibitem[CS]{CS}
M. Chudnovsky and P. Seymour, \emph{The roots of the independence polynomial
of a clawfree graph}, \href{https://doi.org/10.1016/j.jctb.2006.06.001}{J.
Combin. Theory Ser. B \textbf{97} (2007), 350--357}.

\bibitem[E]{E}
A. Engstr\"om, \emph{Inequalities on well-distributed point sets on circles},
\href{https://emis.de/ft/14440\#page=3}{J. Inequal. Pure Appl. Math.
\textbf{8} (2007), no. 2, Article 34}.

\bibitem[L]{L}
B. Lass, \emph{Mehler formulae for matching polynomials of graphs and
independence polynomials of clawfree graphs},
\href{https://doi.org/10.1016/j.jctb.2011.12.003}{J. Combin. Theory Ser. B
\textbf{102} (2012), 411--423}.

\bibitem[LR]{LR}
J. D. Leake and N. R. Ryder, \emph{Generalizations of the matching
polynomial to the multivariate independence polynomial},
\href{https://doi.org/10.5802/alco.63}{Algebr. Comb. \textbf{2}
(2019), 781--802}.

\bibitem[LO]{LO}
P. J. Looges and S. Olariu, \emph{Optimal greedy algorithms for indifference
graphs}, \href{https://doi.org/10.1016/0898-1221(93)90308-I}{Comput.
Math. Appl. \textbf{25} (1993), no. 7, 15--25}.
\end{thebibliography}
\end{document}